\documentclass[11pt,a4paper]{article}

\newcommand{\PaperTitle}{A sharp threshold for moment ratios of phase-type distributions}
\newcommand{\RunningTitle}{Moment ratios of phase-type distributions}
\newcommand{\PaperSubject}{Probability theory and finite Markov chains}
\newcommand{\PaperDate}{%
  Version 2, 18 December 2026%
  \qquad \href{https://hexagonmath.org/2612.03584v1}{First version}}
\newcommand{\RevisionNote}{A direct proof now treats the five integer orders together.}
\newcommand{\AuthorName}{Niklas Friedrich Gerstner}
\newcommand{\AuthorEmail}{research@niklas.id}
\newcommand{\AuthorID}{0009-0003-0572-2408}
\newcommand{\Affiliation}{Independent Researcher}
\newcommand{\Keywords}{Phase-type distributions, Erlang distribution, moment inequalities, absorption times}
\newcommand{\MSC}{Primary 60E15, secondary 60J27 and 60E05}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=30mm,top=27mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,fancyhdr}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\AuthorName},
            pdfsubject={\PaperSubject},pdfkeywords={\Keywords}}
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\ifdefined\pdfinfoomitdate
\fi

\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\TitleBlock}[1]{%
  \thispagestyle{plain}
  \begin{center}
    {\LARGE\bfseries #1\par}
    \vspace{0.85em}
    {\large\AuthorName\par}
    \vspace{0.2em}
    {\small\Affiliation\par}
    {\small\href{mailto:\AuthorEmail}{\texttt{\AuthorEmail}}\quad
      \href{https://orcid.org/\AuthorID}{ORCID \AuthorID}\par}
    \vspace{0.45em}
    {\small\PaperDate\par}
    {\small\itshape\RevisionNote\par}
  \end{center}%
}
\newcommand{\Classifications}{%
  \par\smallskip
  \noindent\textit{Keywords.} \Keywords.\par
  \noindent\textit{2020 Mathematics Subject Classification.} \MSC.\par
  \smallskip
  \noindent{\small
  \hyperref[proof-checks]{Proof checks, p.~\pageref*{proof-checks}}\qquad
  \hyperref[ai-use]{Contributions and use of AI, p.~\pageref*{ai-use}}\par}
}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ph}{\mathcal P}
\newcommand{\g}{\gamma_s}
\newcommand{\rise}[2]{(#1)_{#2}}
\DeclareMathOperator{\Gam}{Gamma}
\DeclareMathOperator{\er}{Erl}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\diag}{diag}

\begin{document}
\TitleBlock{A sharp threshold for moment ratios\\of phase-type distributions}
\begingroup
\small
\noindent\textbf{Abstract.}
How many states does a Markov chain need to match the first few
moments of a waiting time? Let $m_r=\mathbb E[T^r]$, with $m_0=1$,
for a phase-type law of positive mean with at most $s$ transient states.
For real $k\ge1$, we prove that the Erlang bound
$m_{k-1}m_{k+1}/m_k^2\ge 1+1/(s+k-1)$ holds in every dimension
if and only if $k\le5$. For any fixed $s$ it holds on a longer
interval. For each fixed $k>5$, a directed ring with
one exit violates it in all sufficiently large dimensions.
Applying the bounds to a remaining waiting time can reveal far more
states than applying them directly. Keep the first five moments of
an exponential law of mean one and lower its sixth moment from
$720$ to $685$. A finite chain can still match all six numbers,
but it needs at least 87 transient states.
We also give lower confidence bounds on the number of states
needed for the whole law. If a fit may put mass at zero, no
fixed-sample test of a one-state match to finitely many moments
has power above its size anywhere in the phase-type class.
\Classifications
\endgroup

\section{Matching five moments of a service time}

A customer needs 2, 19 or 26 stages of service, with probabilities
$0.10$, $0.05$ and $0.85$. The stage durations are independent
exponential times of mean one, independent of the number of stages. The diagram shows
one way to model the total service time. A state records how many
stages remain. Customers who start at different points share the
last stages.
\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(107,19)
  \newcommand{\stage}[2]{%
    \put(#1,4){\circle{7}}%
    \put(#1,4){\makebox(0,0){\small $#2$}}}
  \newcommand{\startat}[2]{%
    \put(#1,16){\makebox(0,0){\small $#2\%$}}%
    \put(#1,13){\vector(0,-1){5.5}}}
  \stage{7}{26}\stage{37}{19}\stage{67}{2}\stage{83}{1}
  \startat{7}{85}\startat{37}{5}\startat{67}{10}
  \put(10.5,4){\line(1,0){7.5}}
  \put(22,4){\makebox(0,0){$\cdots$}}
  \put(26,4){\vector(1,0){7.5}}
  \put(40.5,4){\line(1,0){7.5}}
  \put(52,4){\makebox(0,0){$\cdots$}}
  \put(56,4){\vector(1,0){7.5}}
  \put(70.5,4){\vector(1,0){9}}
  \put(86.5,4){\vector(1,0){9}}
  \put(98,4){\makebox(0,0)[l]{\small Exit}}
\end{picture}
\end{center}

\noindent
Could a shorter chain reproduce the first five moments of the
service time? The smallest such chain has 25 transient states. Once we include the sixth
moment, we need all 26 states, even if the chain can revisit states
or start in a state chosen at random. Section~\ref{sec:jump} gives the
two chains. Their sixth moments differ by less than $0.017\%$.
Here the moments are exact. Section~\ref{sec:sample} considers
what we can infer from a sample.

Fitting a small Markov chain to a few moments of a service time
is a standard problem in queueing theory~\cite{OH,BHT}. Related questions
arise in statistical kinetics. Barato and Seifert~\cite{BS}, for
instance, studied what the skewness and kurtosis of cycle times can
tell us about the number of intermediate states in a reaction with
a single cycle. We use three
adjacent raw moments and allow returns to any transient state.

\subsection{The comparison}

Let $T$ be the almost surely finite time to absorption in a
time-homogeneous continuous-time Markov chain. For a positive
integer $s$, let $\Ph_s$ be the class of such laws of positive
mean with at most $s$ transient states. These are phase-type (PH) distributions. We allow a random
initial state and an initial probability of absorption. We call a transient
state a \emph{phase} and write $T\in\Ph_s$ when the law of $T$
belongs to this class.

Write $m_r(T)=\E[T^r]$ for real $r\ge0$, with $t^0=1$ also at $t=0$.
We omit $T$ when the law is clear. In particular $m_0=1$ even if
$\Prob(T=0)>0$. For real $k\ge1$ put
\[
  H_k(T)=\frac{m_{k-1}m_{k+1}}{m_k^2},\qquad
  \g(k)=1+\frac{1}{s+k-1},\qquad
  L_s(k)=\inf_{T\in\Ph_s}H_k(T).
\]
The ratio $H_1$ is one plus the squared coefficient of variation.
For $k>1$ we give long waits more weight. If we give a time
$t$ weight $t^{k-1}/m_{k-1}$, the mean and variance under the new
law are $m_k/m_{k-1}$ and $m_{k+1}/m_{k-1}-(m_k/m_{k-1})^2$.
Thus $H_k$ is one plus the squared coefficient of variation under
this law.
The sum of $s$ independent exponential times of common mean $b>0$
has the Erlang law $\er(s,b)$ and satisfies $H_k=\g(k)$ at every order.

Whenever $H_k\ge\g(k)$, we can read off a lower bound on $s$
\begin{equation}\label{eq:count}
  s\ge B_k(T),\qquad B_k(T)=\frac{1}{H_k(T)-1}-(k-1).
\end{equation}
We ask which values of $k$ make \eqref{eq:count} valid
for every $s$. We use $\Gam(a,r)$ for the gamma law with shape $a$
and rate $r$, so that $\er(s,b)=\Gam(s,1/b)$. We write $(v)_z=\Gamma(v+z)/\Gamma(v)$ for $v>0$ and
$z>-v$. At an integer $j\ge1$ this is $v(v+1)\cdots(v+j-1)$.

\begin{theorem}[Uniform threshold]\label{th:main}
For $1\le k\le 5$ and every integer $s\ge 1$, $L_s(k)=\g(k)$.
The minimizers are the Erlang laws $\er(s,b)$, $b>0$, with an
optional atom at zero for $k>1$. There is a single sequence
$T_s\in\Ph_s$ such that, for each fixed real $k>5$,
\[
 H_k(T_s)<\g(k)
 \quad\text{for all sufficiently large }s,\qquad
 \frac{1}{H_k(T_s)-1}-(s+k-1)\ \longrightarrow\ \infty .
\]
\end{theorem}

In the counterexamples, the required size of the ring depends on
$k$. What if we fix the number of states first?

\begin{theorem}[Fixed dimension]\label{th:finite}
For each $s$, the infimum $L_s(k)$ is attained, exceeds one
and depends continuously on $k\ge1$. The orders at which $L_s(k)=\g(k)$ form an interval
$[1,K_s]$ if its endpoint $K_s$ is finite and $[1,\infty)$ if
$K_s=\infty$. In both cases
\[
  K_s>5\quad\text{for every finite }s,\qquad
  \limsup_{s\to\infty}(K_s-5)\log s\le\log 384.
\]
For $1\le k<K_s$, every minimizer $T$ satisfies
$(T\mid T>0)\sim\er(s,b)$ for some $b>0$, and $\Prob(T=0)=0$
is also necessary at $k=1$. If $K_s<\infty$, a strictly positive non-Erlang law also attains
the minimum at $K_s$. For each such law $T$, the derivative of
$H_k(T)-\g(k)$ with respect to $k$ is strictly negative at $K_s$.
\end{theorem}

For example, $B_5$ uses moments four, five and six and never
overestimates the required number of states. Moving one order higher, $B_6$ uses moments
five, six and seven and can overestimate that number by an
arbitrarily large amount. The second theorem explains
why any search for violations close to order five has to consider
large chains. Proposition~\ref{prop:early} gives $K_s<67$ for
every $s\ge6$.

\subsection{Earlier results}

Aldous and Shepp~\cite{AS} minimized the coefficient of variation,
which settles $k=1$. At equal means O'Cinneide's convex order
comparison~\cite{OB,HHHT} also bounds individual moments of order at
least one from below. Such bounds on the numerator and denominator
do not by themselves bound their ratio. For integer $k$ the law weighted by $T^{k-1}$ admits a
representation with at most $ks$ phases~\cite[Theorem~3.5]{BN}.
Applying the variance bound to that representation gives
$H_k\ge 1+1/(ks)$. For $s,k>1$ this is weaker than $\g(k)$.

For acyclic chains the three-moment regions of Bobbio, Horv\'ath
and Telek~\cite[Theorems~3.1 and~3.2]{BHT} include the lower bound
on $H_2$. Osogami and Harchol-Balter~\cite[Lemmas~2 and~3]{OH}
give a mixture comparison and this bound for their $r$-value.
In work on strong stability preserving Runge-Kutta methods,
Weng, Yu and Zhu~\cite[eq.~(4.4)]{WYZ} proposed the bound
$H_k\ge\g(k)$ at every positive integer order. They gave the
first two orders, proved the acyclic case and tested orders
three to five numerically.

Gottlieb et al.~\cite[Theorems~6 and~7, Example~2 and Remark~5]{GGL}
gave a six-state counterexample at $k=71$. They also proved the
second-order comparison, including the case of an initial atom,
and reported a proof at $k=3$. Their example is a ring with one
exit and two holding rates. A working note in the associated
repository~\cite{RK} reduces the fourth-order problem to inequalities
for the returns to one state. It leaves several boundary cases open.

\subsection{Idea of the proof}

A chain with $s$ states can visit one state a hundred times.
If we count each visit as a new stage, we lose any useful bound
on $s$. Instead, at the starting state we sum over all excursions
that return there. Once the chain leaves for the last time, its
remaining path uses at most $s-1$ states. Repeating this argument
gives a finite mixture of products. Each has at most $s$ factors,
one per state on the path left after erasing loops~\cite[Propositions~4.2 and~4.6]{Lawler}.

For a chain without returns, a simplex average turns the product
into a mixture of Erlang transforms~\cite[Theorem~6]{GGL}. With
returns the same average gives transforms of the form $(1-A)^{-s}$.
The first six derivatives of $A$ contain all the information we
need. Induction on the number of states gives four inequalities
among them. Two polynomial identities then give the bound at order
five. We begin with the step that passes from this order to lower
ones, since we also need it in the induction.

Section~\ref{sec:cycle} shows how a single extra circuit can change
the answer above order five. Section~\ref{sec:finite} studies the
transition at fixed dimension. Readers interested in fitting moments
can go directly to Section~\ref{sec:jump} after Theorem~\ref{th:main}.
Section~\ref{sec:sample} explains why a sample can rule out a small
chain for the whole law even when it cannot rule out a one-phase
match to any fixed number of moments.

\section{Descent in the order variable}\label{sec:down}

To pass from order $K$ to order $k<K$, we have to remove a factor
$t^{K-k}$ from the weight on a wait of length $t$. Conditioning on a
suitable gamma variable will let us do this, provided the comparison
at $K$ holds after every exponential tilt.

We may assume $T>0$ almost surely. Conditioning on $T>0$
leaves $H_k$ unchanged for $k>1$ and multiplies $H_1$ by
$\Prob(T>0)$. For a strictly positive PH law write its density as
$f(t)=\alpha\exp(tQ)q$, where $\alpha$ is the starting row,
$Q$ is the transient block of the generator, $\ind$ is the column
of ones and $q=-Q\ind$ is the column of exit rates. Exponential tilting by $\exp(-ut)$, $u\ge 0$, preserves
the dimension bound~\cite{Asm,AAI}. In fact, let
$I$ be the identity matrix and put $v=(uI-Q)^{-1}q$,
$D=\diag(v)$.
After removing unused states, $v>0$. The tilted density has representation
\[
  \frac{\alpha D}{\alpha v},\qquad D^{-1}(Q-uI)D,\qquad D^{-1}q
\]
for the start, subgenerator and exit column. The row sums of the
new subgenerator are $-D^{-1}q$. Multiplying out the new density
gives $\exp(-ut)f(t)/(\alpha v)$.

Why introduce a gamma variable? The density of $Y/X$ at $u$,
given $X=t$, will be proportional as a function of $t$ to
$t^{K-k}\exp(-ut)$. Thus conditioning converts the weight at $k$
to the tilted weight at $K$.

\begin{lemma}[Descent]\label{lem:down}
Let $T$ be a strictly positive PH time. Fix $1\le k<K$,
$b=K-k$ and $a>b$.
If all exponential tilts of $T$ by $\exp(-uT)$ for $u\ge0$
satisfy $H_K\ge 1+1/a$, then $H_k(T)\ge 1+1/(a-b)$.
More precisely, let $X$ have the $T^{k-1}$-weighted law, with mean $m$,
and take an independent $Y\sim\Gam(b,1)$ (shape, rate).
Put $U=Y/X$, $c=m/(a-b)$ and $Z=X+cY$. Then
\begin{align}
 m^2\left(H_k(T)-1-\frac{1}{a-b}\right)
   &=\E\left[\Var(Z\mid U)-\frac{(\E[Z\mid U])^2}{a}\right]\nonumber\\
   &\quad+\left(1+\frac1a\right)\Var(\E[Z\mid U]).      \label{eq:descent}
\end{align}
Both terms on the right are nonnegative.
\end{lemma}

\begin{proof}
The conditional density of $U$ given $X=t$ is
$t^b u^{b-1}\exp(-ut)/\Gamma(b)$. Thus the conditional law of $X$
given $U=u$ weights the original law by $t^{K-1}\exp(-ut)$.
As $Z=(1+cU)X$, its conditional variance is at least the squared
conditional mean divided by $a$. The right side of
\eqref{eq:descent} equals $\Var(Z)-(\E Z)^2/a$. Independence gives
$\Var(Z)=m^2(H_k-1)+c^2 b$ and $\E Z=m+cb$, proving the identity.
\end{proof}

When $a=s+K-1$, equality in the lower-order bound forces
$\E[Z\mid U]$ to be constant. Put
$G(u)=\E[T^{K-1}\exp(-uT)]$. The density of $U$ is positive on
$(0,\infty)$. By continuity,
\[
  -(1+cu)G'(u)/G(u)=m+cb=ac .
\]
Hence $G(u)/G(0)=(1+cu)^{-a}$. Uniqueness of Laplace transforms
identifies the weighted law as gamma, and removing the power weight
gives $\er(s,c)$. In particular an upper-order result in a smaller
dimension supplies every lower real order in that dimension, including
the ones needed in the induction below.

\section{A simplex of renewal factors}\label{sec:simplex}

The next argument conditions on parts of a path. We need an
inequality for the resulting mixture, even though its moment
ratio need not equal the average of the conditional ratios.
For $\gamma>0$ and nonnegative $v_-,v_0,v_+$, the inequality
$v_-v_+\ge\gamma v_0^2$ is equivalent to
\begin{equation}\label{eq:linear}
  v_+-2\ell v_0+\ell^2 v_-/\gamma\ \ge\ 0 \qquad(\ell\in\R).
\end{equation}
If $v_-=0$, both conditions reduce to $v_0=0$.
For each $\ell$ the left side is linear in the three entries.
The inequality therefore passes to mixtures. If a mixture with
$v_->0$ attains equality, substitute its minimizing value
$\ell=\gamma v_0/v_-$ in \eqref{eq:linear}. Almost every nonzero
component must vanish in that test. Each then has positive first
entry, attains equality and has the same minimizing $\ell$.
Identically zero triples impose no condition. We will
use this observation both on raw moments and on scaled derivatives.

\subsection{Condition on the eventual departure}

We begin with the decomposition of Gottlieb et al.%
~\cite[proof of Theorem~7, Steps~1 and~2]{GGL}.
Fix the starting state. Let $F(z)=\E\exp(zT)$ for $z$ near zero,
$x$ be the mean time spent there on the first visit, $p<1$ the
probability of ever returning after leaving and $r=p/(1-p)$.
Write $U(z)$ for the moment generating function of the time away
conditional on a return, and $V(z)$ for that of the time from
departure to absorption conditional on no return. The chain may be absorbed immediately on departure, so $V$
can include an atom at zero. If $p=0$, put $U\equiv1$. The first holding time is independent of the next state.
The Markov property gives the renewal identity used in~\cite{RK},
\[
 F(z)=\frac{(1-p)V(z)+pU(z)F(z)}{1-xz}
     =\frac{V(z)}{1-A(z)},\qquad
 A(z)=(1+r)xz+r(U(z)-1).
\]
Each conditional time away uses at most $s-1$ transient states.
Indeed stop at either boundary and condition on the desired one. If
$h_i$ is its hitting probability from $i$, remove states with $h_i=0$,
multiply the transition rate to $j$ by $h_j/h_i$ and reweight the
starting distribution by $h_i$, then normalize it. For a transition to the chosen boundary use $h_j=1$ and to the
other boundary use $h_j=0$. The first-step equations preserve total holding rates.
A return requires a positive holding time in at least one other state.

Here we iterate the decomposition on just one of the two terms.
Split $V$ according to the state entered on departure. Repeat
the argument on these terminal paths, leaving $U$ untouched.
Each step removes one available state. This gives a finite mixture
of products
\begin{equation}\label{eq:prod}
 \prod_{i=1}^{s}\frac{1}{1-A_i(z)},\qquad
 A_i(z)=b_i z+r_i(U_i(z)-1),
\end{equation}
where $i$ indexes the successive factors. At a visited state
let $x_i$ be its mean holding time in the current conditional
chain, $r_i$ the expected number of returns and
$b_i=(1+r_i)x_i$. If $r_i>0$, the excursion transform $U_i$
comes from a law on at most $s-1$ phases. Pad shorter products
with $b_i=r_i=0$. Whenever $r_i=0$, take $U_i\equiv1$.
We have conditioned on the outcome of an excursion at each step.
This avoids treating a last departure as a stopping time.

\subsection{Mix all factors at once}

The factors in \eqref{eq:prod} can differ at every state.
Averaging over the simplex lets us treat them as one function
raised to the same power $-s$ on every path.

Let $E_i$ be independent unit exponentials. Their sum $G$ is
$\Gam(s,1)$ and is independent of the uniform simplex vector
$W=(W_1,\ldots,W_s)$, $W_i=E_i/G$, as follows by change of variables. Consequently
\begin{equation}\label{eq:dir}
 \prod_i(1-A_i(z))^{-1}
 =\E\exp\left(\sum_i E_i A_i(z)\right)
 =\E_W\left(1-\sum_i W_i A_i(z)\right)^{-s}.
\end{equation}
The identities hold on a common neighborhood of zero. One may
differentiate under the last integral by compactness of the simplex.
In fact the integrand is a duration transform. Given $W$ and $G$, start with the fixed time $G\sum_i W_i b_i$.
For each $i$ add the durations of an independent Poisson number
of excursions, with mean count $G W_i r_i$ and individual
transform $U_i$. Integrating over $G$ gives the stated
power.

For each value of $W$ the average in \eqref{eq:dir} leaves one
function $A=\sum_i W_i A_i$. Four inequalities among its first
six derivatives will suffice.

\begin{lemma}[Scalar step]\label{lem:scalar}
Let $s\ge 2$ be real. Suppose $A$ is six times differentiable near
zero, $A(0)=0$ and $p_j=A^{(j)}(0)>0$ for
$1\le j\le 6$. Suppose the six numbers
\[
    X_j=\frac{p_j}{(s-1)_j},\qquad (v)_j=v(v+1)\cdots(v+j-1),
\]
are log-convex, meaning $X_j^2\le X_{j-1}X_{j+1}$ for $2\le j\le 5$.
For $m_j=\left.\frac{\dd^j}{\dd z^j}(1-A(z))^{-s}\right|_{z=0}$,
\[
       (s+4)m_4m_6>(s+5)m_5^2 .
\]
\end{lemma}

Here $m_j$ denotes a derivative. We do not assume that $(1-A)^{-s}$
is a moment generating function. We prove the lemma in
Section~\ref{sec:algebra}. Even when some
of the four log-convexity inequalities are equalities, the output
inequality is strict.

\begin{proof}[Proof of Theorem~\ref{th:main} through order five]
Induct on $s$. One transient state gives an exponential law. At
dimension $s$, use the induction hypothesis and Lemma~\ref{lem:down}
in dimension $s-1$. The moments of every return divided by
$(s-1)_j$ are therefore log-convex for $1\le j\le 6$. By
\eqref{eq:linear} the sum of return contributions
$\sum_i W_i r_i U_i^{(j)}(0)/(s-1)_j$ is log-convex. When a return
is present, all six entries are positive for almost every $W$.
The drift increases only the first entry, preserving log-convexity.
Thus $A=\sum_i W_i A_i$ meets the hypotheses
of Lemma~\ref{lem:scalar} whenever a return is present, for almost
every $W$. Every such branch is strict at order five.

With no returns, the integrand in \eqref{eq:dir} is an Erlang transform
of scale $\sum W_i b_i$, with $b_i=0$ at padded factors.
Its fifth ratio is sharp. Equality in the mixture forces that scale
to be constant because $m_5/m_4=(s+4)\sum W_i b_i$.
The simplex has full support, so all $s$ holds have the same
positive mean, with no padding, and the scale is common across branches.
This proves the bound and equality statement at order five.
Lemma~\ref{lem:down} gives the lower orders. Reinstating an
initial zero atom gives the stated distinction at $k=1$.
\end{proof}

\section{Two polynomial certificates}\label{sec:algebra}

Only two features of the sixth derivative matter at first.
It appears linearly, and reducing it can only hurt the inequality.
The fourth and fifth derivatives have a different useful property.
No term of total order six can contain two of them. These facts
let us reduce the four log-convexity constraints to two cases.

\begin{proof}[Proof of Lemma~\ref{lem:scalar}]
Replace $A(z)$ by $A(zX_2/X_3)$. This multiplies both sides
by $(X_2/X_3)^{10}$ and makes the new $X_2$ and $X_3$ equal.
Keep the same symbols for the rescaled derivatives. In this
calculation $b$ denotes a ratio. Put
\[
 a=p_1,\qquad 1+x=X_1/X_2,\qquad
 b=X_4/X_3,\qquad h=X_5/X_4=1+d .
\]
Then $a>0$, $x,d\ge0$, $1\le b\le h$ and
\begin{equation}\label{eq:sh}
  p_j=\frac{a(s)_{j-1}}{1+x}v_j\quad(2\le j\le 6),\qquad
  (v_2,v_3,v_4,v_5,v_6)=(1,1,b,bh,e),\qquad e\ge bh^2.
\end{equation}
The derivative $p_6$ enters $m_6$ with coefficient $s$ and does
not enter $m_4,m_5$. Thus take $e=bh^2$. No product involving
two derivatives of order at least four occurs through order six.
It follows that the three moments are affine functions of $b$ with
$h$ fixed. The linear test \eqref{eq:linear} permits restriction to
the two endpoints $b=h$ and $b=1$. We apply the test to the
triple of moments because the determinant itself is quadratic
in $b$. Label the two cases $L=3$ and $L=4$, respectively. In either case $v_j=(1+d)^{\max(0,j-L)}$.

Set $w=s-2$ and clear denominators by forming
\[
 P_L=(1+x)^5\big[(s+4)m_4m_6-(s+5)m_5^2\big].
\]
The coefficient of $a^2$ in $P_L$ is
$D(1+x)^3(1+d)^{2(5-L)}$, where
$D=s^4(s+1)^2(s+2)^2(s+3)$. The only negative terms independent
of $d$ are multiples of $a^3x^3$, $a^4x^3$ or $a^5x^3$ by
powers of $w$. For example, the coefficient of $a^2 x^3 d^0$
is $D$, and that of $a^3 x^3 d^0 w^{10}$ is $-2$.
This suggests extracting the square $Da^2x^3(1-sa)^2$.
The three terms of $B$ below address the three groups in order.
After removing $Da^2B$, the remaining negative terms, apart from
powers of $w$, are $a^3x^3d^j$ for $j=1,2,3$ and $a^4d^2$ when
$L=3$, and $a^3x^jd$ for $j=0,1,2$ when $L=4$. These terms
explain the two different corrections to $B$.
\begin{align*}
 B&=x^3(1-sa)^2+s^2ax^2\big(3-3ax+(ax)^2\big)
           +4s^2a^2x^2(1-ax)^2,\\
 B_3&=B+3x^3(d+d^2+d^3)(1-sa)^2+s^2a^2d(1-d)^2,\\
 B_4&=B+a\big[w^2\big(6(1-d)^2+d^2\big)+12(w+1)(1-2d)^2\\
    &\hspace{35mm}{}+6s^2x(1-3d+3d^2)+w^2x^2(1-d)^2\big].
\end{align*}
Both $B_3$ and $B_4$ are nonnegative, since
$4(3-3v+v^2)=(2v-3)^2+3$ and
$4(1-3d+3d^2)=3(1-2d)^2+1$.

The required finite algebraic check is
\begin{equation}\label{eq:cert}
   P_L-Da^2 B_L-69120\,a^9 \in \mathbb{Z}_{\ge0}[a,x,d,w]
   \qquad(L=3,4).
\end{equation}
Since $s=w+2$, this proves $P_L>0$ for $a>0$.

To check the expansion, let $s$ be the exponent parameter in
$F=(1-A)^{-s}$. Differentiate $(1-A)F'=sA'F$ a total of
$j-1$ times to get
\begin{equation}\label{eq:bell}
 m_0=1,\qquad
 m_j=\sum_{i=1}^{j}\left[s\binom{j-1}{i-1}+
         \binom{j-1}{i}\right]p_i m_{j-i}.
\end{equation}
Here $\binom{j-1}{j}=0$.
Replace $1/(1+x)$ in \eqref{eq:sh} by an indeterminate $q$.
Use \eqref{eq:bell} for $j=1,\ldots,6$ and form the bracket in
$P_L$. In this bracket replace each power $q^r$ by $(1+x)^{5-r}$,
including $q^0$. Every factor $q$ costs at least two derivative
orders, so $r\le5$. Subtract $Da^2B_L$ and collect like terms.
\begin{center}
\begin{tabular}{@{}crrrrr@{}}
\toprule
&\multicolumn{2}{c}{$P_L$} & \multicolumn{3}{c}{$P_L-Da^2B_L$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-6}
$L$ & Terms & Negative & Terms & Negative & $[a^9x^0d^0w^0]$\\
\midrule
3 & 1,237 & 37 & 1,225 & 0 & 69,120\\
4 & 885 & 40 & 870 & 0 & 69,120\\
\bottomrule
\end{tabular}
\end{center}
The last column is the coefficient of the pure power $a^9$.
Subtracting $69120\,a^9$ therefore leaves only nonnegative
coefficients, as claimed in \eqref{eq:cert}. The companion file
\texttt{checks/polynomial.py} performs this expansion over the
integers.
\end{proof}

\subsection{An integer proof without descent}\label{sec:integer}

There is a second way to close the induction for the five integer
orders. It avoids applying the descent lemma to the excursion
laws. This distinction matters for verification, since the argument
then uses only moments through order six.

\begin{proposition}[All five scalar inequalities]\label{prop:integer}
Under the hypotheses of Lemma~\ref{lem:scalar}, put
\[
  D_k=(s+k-1)m_{k-1}m_{k+1}-(s+k)m_k^2 .
\]
Then $D_k>0$ for $k=1,\ldots,5$.
\end{proposition}

\begin{proof}
The case $k=5$ is Lemma~\ref{lem:scalar}. For the other four,
write $a=p_1$ and $t_j=X_{j+1}/X_j$ for $1\le j\le4$. Set
\[
 x=t_1,\qquad q=t_2-t_1,\qquad d=t_3-t_2,\qquad e=t_4-t_3 .
\]
Here $a,x>0$ and $q,d,e\ge0$. Use $p_{j+1}=p_j(s-1+j)t_j$
and the recurrence \eqref{eq:bell}. To isolate the terms of
uncertain sign put $C_1=C_2=0$ and
\begin{align*}
 C_3&=a^2x^2s^5(q-sa)^2,\\
 C_4&=a^2x^2s^7q^2(q-sa)^2
    +2a^3x^3s^7(s+2)^2(x-d)^2
    +a^4xs^9q(q-4x)^2 .
\end{align*}
Substitute $s=2+w$. For each $k=1,\ldots,4$, expansion of
$D_k-C_k$ in $a,x,q,d,e,w$ gives only nonnegative coefficients.
In particular the coefficient of $a^{2k-1}x$ is $8$, $24$,
$192$ and $2880$, respectively. This term is positive even when
$q=d=e=w=0$. Since $C_k\ge0$, the claim follows.
The files \texttt{checks/polynomial.py} and
\texttt{IntegerOrders.lean} give the expansion and a formal
proof of the inequalities, respectively.
\end{proof}

To see how the proposition applies, first condition on positive
time. For each path integrate over the interior of its simplex,
which has full measure. A branch without returns is an Erlang
row $m_j=(s)_j b^j$ with $b>0$. On a branch with returns,
the derivatives $p_1,\ldots,p_6$ are a positive weighted sum
of excursion moments, with a nonnegative addition to $p_1$.
By induction at budget $s-1$ and the linear tests
\eqref{eq:linear}, the normalized entries are log-convex.
The proposition now supplies all five inequalities at once.
Averaging over the paths and simplex weights preserves them by
the same tests. An initial probability $1-p$ of absorption,
$0<p\le1$, divides $H_1$ by $p$ and leaves $H_2,\ldots,H_5$
unchanged. The earlier argument still gives the equality cases
and the passage to real orders.

\section{How a return lowers the ratio}\label{sec:cycle}

In the diagram the chain leaves state 3 for the exit with
probability $1-q$ or continues with probability $q$. A path that
exits on its second visit has nine holding times in six states.
A return can therefore reduce relative variance. The difficulty
is that the number of returns is itself random.

\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(108,28)
  \newcommand{\stage}[3]{%
    \put(#1,#2){\circle{6}}%
    \put(#1,#2){\makebox(0,0){\small $#3$}}}
  \stage{20}{22}{1}\stage{44}{22}{2}\stage{68}{22}{3}
  \stage{68}{5}{4}\stage{44}{5}{5}\stage{20}{5}{6}
  \put(13,22){\makebox(0,0)[r]{\small Start}}
  \put(14,22){\vector(1,0){3}}
  \put(23,22){\vector(1,0){18}}
  \put(47,22){\vector(1,0){18}}
  \put(71,22){\vector(1,0){21}}
  \put(94,22){\makebox(0,0)[l]{\small Exit}}
  \put(81.5,24.8){\makebox(0,0){\small $1-q$}}
  \put(68,19){\vector(0,-1){11}}
  \put(70,13.5){\makebox(0,0)[l]{\small $q$}}
  \put(65,5){\vector(-1,0){18}}
  \put(41,5){\vector(-1,0){18}}
  \put(20,8){\vector(0,1){11}}
\end{picture}
\end{center}

We let the ring grow and choose the exit probability so that
almost all paths leave at the first opportunity. After weighting
by $T^{k-1}$, almost all the mass will instead be on paths that
make exactly one extra circuit.

\begin{proof}[Proof of Theorem~\ref{th:main} above order five]
Put $p=k-1>4$. Take $T_1$ exponential. For $s\ge2$ arrange $s$
states in a directed ring with independent unit-rate exponential
holding times. Start at state 1. Choose $r\in\{1,\ldots,s\}$
and $0<q<1$. On leaving state $r$, exit with probability $1-q$
or continue with probability $q$. All other transitions are deterministic. The number $J$ of extra circuits has probabilities
$(1-q)q^j$ for $j\ge0$, and $T\mid J=j$ is $\Gam(r+js,1)$.
Under weighting by $T^p$ the circuit probabilities are proportional to
\[
 q^j (r+js)_p,\qquad j=0,1,\ldots,
\]
and the conditional shape increases by $p$. With expectations now
taken under these weights, let $u=r+p+s\E J$. Total variance gives
\begin{equation}\label{eq:ring}
  H_k-1=\frac{1}{u}+\frac{s^2\Var J}{u^2}.
\end{equation}
If $J$ were always one, the first term would beat the Erlang
value $1/(s+p)$ by about $r/s^2$ for $r=o(s)$. To keep the
second term small, we ask that the relative weights at zero and
two circuits both be $o(s^{-2})$. Their orders of magnitude are
$(r/s)^p/q$ and $q$. The two requirements leave room for a
slowly growing $r$ precisely when $p>4$.

Choose $r=\lceil\log_2 s\rceil$ and $q=1/(s^2r)$. Relative to the
weight at $j=1$, the weight at $j=0$ is $O_p(r^{p+1}s^{2-p})$
and the sum at $j\ge 2$, even with a factor $j^2$, is
$O_p(1/(s^2r))$. Here the subscript allows constants depending
on $p$. Indeed $(v)_p\sim v^p$ as $v\to\infty$ and
$\sum_{j\ge 2} j^{p+2}q^{j-1}=O_p(q)$. Both estimates are
$o(s^{-2})$. Consequently $\E J=1+o(s^{-2})$ and
$\Var J=o(s^{-2})$. Equation~\eqref{eq:ring} yields
\[
 H_k-\g(k)\sim-\frac{r}{s^2},\qquad
 \frac{1}{H_k-1}-(s+p)\sim r .
\]
The choices of $r$ and $q$ do not depend on $p$.
\end{proof}

\subsection{An explicit sixth-order example}

For a concrete violation at $k=6$, take
$s=1818$ and a single exit gate at the initial state. Give this gate
mean hold $x$ and continue with probability $q$, where
\[
   x=0.4516,\qquad q=1.886\cdot10^{-9}.
\]
These decimals are exact. All other states have mean hold one.
Put $n=s-1$ and $\rho=q/(1-q)$.
The transform is $(1-A(z))^{-1}$ with
$A(z)=(1+\rho)xz+\rho((1-z)^{-n}-1)$. For an exact sign check
one can use rational arithmetic in \eqref{eq:bell} with its
\emph{exponent parameter} set to one and
$p_1=(1+\rho)x+\rho n$, $p_j=\rho(n)_j$ for $2\le j\le7$.
The ratio $m_5m_7/m_6^2-(s+6)/(s+5)$ lies strictly between
$-3.13\cdot 10^{-12}$ and $-3.12\cdot 10^{-12}$.
The difference is small, so the exact comparison matters here.

\subsection{An upper estimate near the threshold}\label{sec:near}

Keep the exit at the initial state. Fix $x,d,C>0$ and take
$n=s-1$, $q=d/s^2$ and $p=4+C/\log s$, with natural logarithm.
For all sufficiently large $s$ we have $0<q<1$ and $4<p\le5$.
Conditionally on $J=j$ the duration is a sum of independent gamma
variables of shapes $j(s-1)$ and $j+1$, with the second multiplied
by $x$ and a zero first term if $j=0$. Write
$w_j=q^j\E[T^p\mid J=j]/\sum_{i\ge0}q^i\E[T^p\mid J=i]$ for
the probability of $j$ circuits after weighting. Then
\begin{equation}\label{eq:weights}
 \frac{w_0}{w_1}\sim\frac{24x^4\exp(-C)}{d s^2},
 \qquad
 \frac{w_2}{w_1}\sim\frac{16d}{s^2}.
\end{equation}
Indeed, for each fixed $j\ge1$ the ordinary moments of orders $z$
divided by $(js)^z$ tend to one uniformly for $z$ in a compact
positive interval. This follows by scaling the sum of exponentials
and bounding a larger integer moment. The same bound with
$[(1+j)s]^z$ and a fixed multiplicative constant works for every $j$.
Thus the total contribution of $j\ge3$ to probability and to the
first two moments of $T/s$ under power bias is $O(s^{-4})$.

For $j=1$, take independent $Y\sim\Gam(n,1)$ and $W\sim\Gam(2,1)$.
Uniformly for $4\le z\le7$,
\begin{align*}
 \frac{\E(Y+xW)^z}{(n)_z}
  &=1+\frac{2xz}{n+z-1}
      +\frac{3x^2 z(z-1)}{(n+z-1)(n+z-2)}+O(n^{-3}).
\end{align*}
Taylor's remainder is bounded by a constant times
$W^3(Y^{z-3}+W^{z-3})$. The logarithm of the right side is
\[
 \frac{2xz}{n}
 +\frac{-2xz(z-1)+3x^2z(z-1)-2x^2z^2}{n^2}
 +O(n^{-3}).
\]
Its second forward difference at $p$ is
$(-4x+2x^2)/n^2+O(n^{-3})$. The gamma factor alone gives the ratio
$1+1/(n+p)$. Accounting for the difference between $n$ and $s$,
the scaled contribution from a single circuit is $1-4x+2x^2$.
For $j=0,1,2$ the conditional means of $T/s$ after weighting
converge to $j$ and the variances go to zero. The change to the
mean of $T/s$ from the rarer components is $O(s^{-2})$, and so
alters the leading squared coefficient of variation by $O(s^{-3})$.
The variance between the conditional means is
$w_0+w_2+o(s^{-2})$, since the means for $j=0$ and $j=2$ are each
asymptotically one unit from the mean for $j=1$. Total variance and
\eqref{eq:weights} now give
\[
 \lim_{s\to\infty} s^2\big(H_{p+1}-\g(p+1)\big)
    =1-4x+2x^2+\frac{24x^4\exp(-C)}{d}+16d .
\]
The constant $384$ comes from completing two squares. At
$C=\log384$ the right side is
\[
  (1-2x)^2+\left(4\sqrt d-\frac{x^2}{4\sqrt d}\right)^2.
\]
It vanishes at $x=1/2$, $d=1/64$. With this choice the limit is
$-1/4+96\exp(-C)$, strictly negative for every $C>\log384$.
By Lemma~\ref{lem:down}, $K_s\le 5+C/\log s$ for all sufficiently
large $s$. This proves the upper estimate in Theorem~\ref{th:finite}.

\subsection{A finite endpoint in every dimension from six on}

\begin{proposition}\label{prop:early}
For every $s\ge6$ the bound fails at order $67$ for some law
with $s$ transient states. In particular $K_s<67$ for every such $s$.
\end{proposition}

\begin{proof}
For $6\le s\le9$ use a single gate as above. The table gives
exact terminating decimals for the inputs. Its last column is a
strict upper bound obtained by rational arithmetic.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$s$&$k$&$x$&$q$&Upper bound on $H_k-\g(k)$\\
\midrule
6&67&0.886&$1.4\cdot10^{-8}$&$-3.40\cdot10^{-7}$\\
7&30&0.77&$3\cdot10^{-7}$&$-2.00\cdot10^{-6}$\\
8&22&0.71&$7\cdot10^{-7}$&$-2.19\cdot10^{-5}$\\
9&18&0.66&$1.2\cdot10^{-6}$&$-3.58\cdot10^{-5}$\\
\bottomrule
\end{tabular}
\end{center}
For verification, let $d_j=m_j/j!$, $d_0=1$. The gate transform gives
\[
 (1-q)d_j=xd_{j-1}+q\sum_{i=1}^{j}\binom{s-2+i}{i}d_{j-i},
 \qquad H_k=\frac{(k+1)d_{k-1}d_{k+1}}{k\,d_k^2}.
\]
Failure at an earlier order implies failure at order 67 for
some law in the same dimension by Lemma~\ref{lem:down}.

For $s\ge10$ set $p=66$, $r=1$ and use equal rates. Put
\[
 A_j=\binom{p+js}{p},\qquad q=A_2^{-1/2},\qquad
 h_s=\sqrt{A_2}/A_1.
\]
Relative to $J=1$, the biased masses at zero and two are both
$h_s$. The ratios $A_{j+1}/A_j$ decrease by the product formula.
Hence, for $i\ge1$, the relative mass at $J=1+i$ is at most
$h_s^i$. Summing the resulting geometric series with weights $i^2$
gives
\[
 W=\E[(J-1)^2]\le h_s+h_s\frac{1+h_s}{(1-h_s)^3}.
\]
For $s\ge10$ the sequence $s(s+1)h_s$ decreases. Its successive
ratio, bounding the geometric mean of $(2s+p+i)/(2s+i)$ for
$i=1,2$ by its first term, is at most
\[
 \frac{(s+2)(s+1)(2s+1+p)}{s(s+1+p)(2s+1)}<1 ,
\]
where the denominator minus numerator at $s=10+z$ is
$62z^2+1102z+4686$. At $s=10$ the integer comparison is
\[
 h_{10}^2=\binom{86}{66}\bigg/\binom{76}{66}^{\!2}
        <\left(\frac{9}{2000}\right)^2 .
\]
With $g(t)=1+(1+t)/(1-t)^3$ increasing on $[0,1)$, we get
\[
 s(s+1)W\le s(s+1)h_s g(h_s)
 <110\,(9/2000)\,g(9/2000)
 =\frac{143356367439}{143499732200}<1.
\]
Now $\E J\ge1-W$ by integrality and $\Var J\le W$. Thus in
\eqref{eq:ring}, $u-(s+p)\ge1-sW>s^2 W$. It follows that
$u(u-s-p)>(s+p)s^2\Var J$, exactly the required strict violation.
\end{proof}

\section{What changes at fixed dimension}\label{sec:finite}

Could chains with a fixed number of states violate the bound
at orders approaching five from above? Such chains would have
to converge, after rescaling and passing to a subsequence, to
the equal-rate serial chain. We will rule out violations in a
neighborhood of that chain.

There are two obstacles to taking this limit. A holding rate can
diverge, effectively removing a state. Also, a vanishing amount of
probability on long paths can carry much of a high moment. We
deal with the first problem by collapsing a fast state and with
the second by normalizing the weighted law. Throughout this section
we condition away any initial atom at zero.

\subsection{Existence despite unbounded rates}

O'Cinneide~\cite{OC} reports weak closure for phase-type laws of
given order. We give a proof with the convention that a limit may
have an atom at zero. This also tracks the loss of a state.

\begin{lemma}[Eliminating a fast state]\label{lem:close}
A proper weak limit of laws with at most $s$ phases has at most
$s$ phases, allowing an initial zero atom. If along a subsequence
one rate of departure tends to infinity, the limit has at most
$s-1$ phases.
\end{lemma}

\begin{proof}
Pad with unused states if needed. If all rates are bounded, take a converging
subsequence of generators and initial vectors. Continuity of the
matrix exponential identifies the limiting survival function at
positive continuity points of the weak limit. Properness makes
every reachable state transient. Remove all others.

Otherwise take a subsequence with a fixed fastest state $i$ and
mean holding time $\eps\to0$. Use the jump chain with probabilities
$p_{j\ell}$ including absorption and with no self loops. Collapse
each $j\to i\to\ell$ to $j\to\ell$. Redistribute initial mass
at $i$ according to its jump probabilities. The new transition
probabilities are $p_{j\ell}+p_{ji}p_{i\ell}$ for $j,\ell\ne i$.
Give visits to $j$ mean hold $\tau_j+p_{ji}\eps$, where $\tau_j$
was the original mean. Any self loops produced by the collapse can
be removed by adding a geometric number of independent exponential
holding times, which again gives an exponential time.
The resulting chain has at most $s-1$ phases.

Couple the two chains along the original jump path. At a retained
visit to $j$, let $J$ be the next state of the original jump chain,
possibly the absorbing state. Use the same unit exponential variable
$E$ for the holding time at $j$ in both chains and an independent
copy $E'$ for a possible visit to $i$. The original step takes
$\tau_j E+\eps\ind_{\{J=i\}}E'$ and the reduced step takes
$(\tau_j+p_{ji}\eps)E$. Their difference is
\[
  \eps\bigl(\ind_{\{J=i\}}E'-p_{ji}E\bigr).
\]
Given the past up to arrival at $j$, the indicator has mean
$p_{ji}$ and is independent of $E,E'$. The difference thus has
conditional mean zero and conditional second moment at most
$4\eps^2$. Pad by zeros after absorption.
Take $M=\lceil\eps^{-3/2}\rceil$. By orthogonality the sum of
the first $M$ differences has second moment at most
$4M\eps^2\to0$. The possible removed initial hold has mean at
most $\eps$. Given a jump path with more than $M$ retained visits,
the original duration dominates $\eps$ times a sum of $M$
independent unit exponentials. This lower bound has mean
$M\eps\to\infty$ and variance $M\eps^2\to0$.
Tightness makes such paths negligible. The original and reduced
times therefore have the same weak limit. Induct on the number of phases, with
zero phases meaning a point mass at zero.
\end{proof}

\subsection{Taking limits of the weighted laws}

Take real $k_j\ge1$ with $k_j\to k<\infty$ and strictly positive
absorption times $T_j$ in $\Ph_s$.
Rescale time so the probabilities
\[
  \nu_j(\dd t)=t^{k_j-1}\Prob(T_j\in\dd t)/\E T_j^{k_j-1}
\]
have mean one, and suppose their second moments $H_{k_j}(T_j)$
are bounded. The common mean gives tightness. Pass to a weak
limit $\nu$ along a subsequence
realizing the lower limit of these second moments. The mean is
one by uniform integrability. Put $p=k-1$. At any positive continuity
point $b$ with mass above it, the conditional residual life
$T_j-b\mid T_j>b$ is PH with the same transient matrix. Its limiting
law, in variable $t-b$, is proportional to
\begin{equation}\label{eq:rest}
 \ind_{\{t>b\}}t^{-p}\nu(\dd t).
\end{equation}
For this convergence, the inverse weights are uniformly bounded
above $b$ and converge uniformly on compact sets there. Tightness
controls the contribution from large $t$.

To recover a single law from these residuals, put
$\mu(\dd t)=t^{-p}\nu(\dd t)$ on $(0,\infty)$ and
$c_b=\mu((b,\infty))$. The limit in \eqref{eq:rest} is PH by
Lemma~\ref{lem:close}. It has no mass at zero because $b$ is a
continuity point. Write $f_b$ for its density in the variable $t-b$.
Then $\mu$ has density $c_b f_b(t-b)$ on $(b,\infty)$.

Each of these functions extends to an entire function of $t$,
by the matrix exponential formula. For two choices of $b$ the
extensions agree almost everywhere on the overlap, hence everywhere.
Let $b$ decrease to zero through continuity points. The resulting
common density is bounded near zero and integrable at infinity
since $t^{-p}\le1$ for $t\ge1$. Thus $\mu$ has finite positive mass.
Let $T_*$ have law $\mu/\mu((0,\infty))$. Its residual laws at
these ages have densities $f_b$. They converge to the law of $T_*$
as $b\downarrow0$, so Lemma~\ref{lem:close} gives $T_*\in\Ph_s$.

Write $w=\nu((0,\infty))>0$. The biased law of $T_*$ is the
restriction to positive times divided by $w$, with mean $1/w$.
Consequently
\begin{equation}\label{eq:weak}
  L_s(k)\le H_k(T_*)=w\int t^2\nu(\dd t)
           \le\liminf_j H_{k_j}(T_j).
\end{equation}
Choose $T_j$ so that $H_{k_j}(T_j)-L_s(k_j)\to0$. Then
\eqref{eq:weak} proves lower semicontinuity. Upper semicontinuity
follows because $L_s$ is the infimum over strictly positive PH
times in $\Ph_s$, each giving a continuous function of $k$. Taking $k_j=k$ proves attainment. Since a
strictly positive PH law has a density, $L_s(k)>1$. For any such
minimizing sequence, equality throughout \eqref{eq:weak} forces $w=1$ and rules out any loss of
second moment.

\subsection{All states are needed}

\begin{proposition}\label{prop:all}
For $s\ge2$ and $k\ge1$, one has $L_s(k)<L_{s-1}(k)$.
Suppose $T_j>0$ almost surely, $T_j\in\Ph_s$, $k_j\to k<\infty$
with $k_j\ge1$, and $H_{k_j}(T_j)-L_s(k_j)\to0$. Normalize the
weighted means to one as above. Then a subsequence has representations
converging to a transient $s$-state representation of an optimizer
at $k$.
\end{proposition}

\begin{proof}
For a minimizer $T$ put $p=k-1$, $a=1/(H_k(T)-1)\ge s+p$
and $c=m_{p+1}/(a m_p)$. The tangent test \eqref{eq:linear} gives
\[
 G(x)=x^p[x^2-2(a+1)cx+a(a+1)c^2],\qquad
 \E G(X)\ge0,\quad \E G(T)=0
\]
for every $X\in\Ph_s$. Indeed, if $u=m_{p+1}(X)/m_p(X)$,
\[
 \frac{\E G(X)}{m_p(X)}=
   \big(H_k(X)-1-1/a\big)u^2+(1+1/a)(u-ac)^2.
\]
Interpret $x^0=1$ also at zero.
Suppose $T$ uses $d<s$ reachable states. Restrict $Q$ and $q$ to
these states. Write $T_i$ for the absorption time when starting
at $i$ and put $v_i=\E G(T_i)$. Then $v\ge0$, with zero on the initial
support. At any $i$ with $v_i=0$, prepend an independent exponential
of mean $\eps$, using one spare state. The right derivative at zero
gives $\E G'(T_i)\ge0$. For powers $x^u$ with $0<u<1$ use the
integrability of $x^{u-1}$ against the bounded density near zero.
Larger powers follow by domination by polynomial moments.

At such a state, integration by parts in the density column
$\exp(Qt)q$ gives
\[
   (Qv)_i=-q_iG(0)-\E G'(T_i)\le0 .
\]
But at $v_i=0$ this is a sum of nonnegative terms $Q_{ij}v_j$.
Thus zero propagates to all reachable neighbors and $v=0$.
A nonnegative left eigenvector of $Q$ at its spectral abscissa
exists by the Perron-Frobenius theorem after a diagonal shift.
Normalize it
to a starting law. Its survival function is exponential and its
ratio is $1+1/(p+1)>1+1/a$. This makes the tangent strictly
positive, a contradiction. Attainment in dimension $s-1$ proves
the strict inequality.

For the compactness assertion use \eqref{eq:rest}. Unbounded
maximum rates along a subsequence would lower the dimension of
every limiting residual to at most $s-1$, hence also that of
$T_*$ by closure. Rates are therefore bounded. Tightness of a residual at any fixed $b>0$ with
mass above it gives tightness of the original $T_j$ as well. Indeed,
for $R>b$,
\[
 \Prob(T_j>R)\le\Prob(T_j-b>R-b\mid T_j>b).
\] For a converging subsequence of their generators
and initial vectors, bounded rates preclude a zero atom. The limit
has the residuals of $T_*$, and sending $b$ to zero identifies it
as $T_*$. All $s$ states must be reachable and hence transient.
\end{proof}

\subsection{Isolation near the serial chain}

For $s=1$ the only positive law up to scale is exponential, so
$K_1=\infty$. Let $s\ge2$ and suppose $k_j\ge1$, $k_j\to k$
and $H_{k_j}(T_j)<\g(k_j)$ with $L_s(k)=\g(k)$.
This sequence is asymptotically minimizing. We show that its limit
in Proposition~\ref{prop:all} cannot be Erlang. To see why, first consider any
$s$-state representation of $\er(s,b)$. Its Laplace transform
has a pole of order $s$ at $-1/b$. Hence
$\det(zI-Q)=(z+1/b)^s$. Writing $d_i=-Q_{ii}$, we have
$\sum_i d_i=s/b$ and
\[
  \frac{s}{b^2}=\operatorname{tr}(Q^2)\ge\sum_i d_i^2
       \ge\frac{1}{s}\left(\sum_i d_i\right)^2=\frac{s}{b^2}.
\]
Thus every rate is $1/b$. The nonnegative matrix $Q+I/b$ is
nilpotent, so there is no cycle. Every path has at most $s$ holds.
The mean $sb$ forces every path of positive probability to have all
$s$ holds. A directed acyclic graph with such a path has a unique
order of its vertices. The representation is therefore the
equal-rate serial chain up to relabeling.

Rescale all times by $1/b$ so that the limiting holding times
have mean one. Use the individual mean holding times as coordinates
together with the probabilities of exceptions, namely late starts and
jumps that skip a state, go backwards or leave the chain early.
From the last state the usual transition is absorption. The usual probabilities adjust
to preserve the row sums. Moment ratios have continuous first
derivatives in these coordinates, jointly in the order. Indeed,
near a transient matrix a fixed-time norm contraction gives
uniform exponential decay with a prefactor. The derivative formula
for the exponential adds at most a linear factor in time. Near
zero the densities and derivatives are uniformly bounded.

Vary just one exceptional probability $\theta$ from zero. To
first order this replaces a fraction $\theta$ of $\Gam(s,1)$ by
$\Gam(s+r,1)$ with either $1-s\le r\le-1$ or $2\le r\le s$. The former skips holds, the latter repeats a segment.
In the latter case the geometric series for repeated returns
justifies the first-order calculation, since gamma moments grow
polynomially in the number of returns. With $p=k-1$ we get
\[
  \left.\frac{\partial}{\partial\theta}\log H_k\right|_{\theta=0}
  =\frac{\rise{s+r}{p}}{\rise{s}{p}}\,
          \frac{r(r-1)}{(s+p)(s+p+1)}>0.
\]
Indeed, in the moment of order $p+i$ the relative contribution
of the replacement is $(s+r)_{p+i}/(s)_{p+i}$. Taking the second
difference for $i=0,1,2$ gives the displayed expression. All these
partial derivatives stay positive in a common neighborhood. Decreasing exceptional probabilities to zero
there only decreases $H_k$. Every serial law is a scale mixture
of $\Gam(s,1)$ by \eqref{eq:dir}, so by \eqref{eq:linear} it
satisfies the bound for all real orders. This excludes the proposed
convergence.

By descent and continuity the validity set is a closed initial
interval. At a finite endpoint $K_s$ take violations at orders
decreasing to $K_s$. Compactness and isolation give a non-Erlang
optimizer at the endpoint. Uniqueness at order five now implies
$K_s>5$. At any order below the endpoint the equality part of
descent proves Erlang uniqueness. The remaining assertion on the
slope follows from the next result.

\subsection{A second crossing for the same law}

\begin{proposition}\label{prop:cross}
Let $T>0$ almost surely, with a non-Erlang law attaining $L_s(K)$
at a finite order $K\ge1$. Put $p=K-1$ and set
$a=1/(H_K(T)-1)$. For $h\ge0$ write
\[
  \Delta(h)=H_{K+h}(T)-1-\frac{1}{a+h}.
\]
Then $\Delta(0)=\Delta(1)=0$, $\Delta'(0)<0<\Delta'(1)$,
$\Delta(h)<0$ for $0<h<1$ and $\Delta(h)>0$ for $1<h<2$.
At $K=K_s$ the comparison here is precisely with $\g(K+h)$.
\end{proposition}

\begin{proof}
Set $c=m_{p+1}/(a m_p)$ and
$Y(t)=\E[T^p\exp(-tT)]/m_p$. Exponential tilting preserves
the class also for small negative $t$, by the same construction
as in Section~\ref{sec:down} above the spectral abscissa.
Optimality gives $Y''Y\ge(1+1/a)(Y')^2$ with equality at zero.
Thus $Y^{-1/a}$ is concave on $(-\eps,\infty)$, tangent at zero
to $1+ct$. Its second derivative vanishes there, and so does the
third, since the second has an interior maximum. It follows that
\[
 D(t)=Y(t)-(1+ct)^{-a}\ge0,\qquad D(t)=O(t^4)\quad(t\to0).
\]
Here $\eps$ can be reduced if needed. If $D$ were identically zero,
removing the power bias would give a gamma law of shape $a-p\ge s$.
The density of any positive PH law on at most $s$ states has leading
power at zero of degree at most $s-1$. Indeed expand
$\exp(-\lambda t)\alpha\exp((Q+\lambda I)t)q$ with
$Q+\lambda I\ge0$ and use a shortest path to an exit. Thus the
only possibility would be $\er(s,c)$.

For $h\ge0$ put $d(h)=m_{p+h}/m_p-\rise{a}{h}c^h$. For
noninteger $0<h<4$ the Mellin identity gives
\begin{equation}\label{eq:mellin}
 d(h)=\frac{1}{\Gamma(-h)}\int_0^\infty D(t)t^{-h-1}\dd t.
\end{equation}
To verify it, subtract the common Taylor terms through degree
$\lfloor h\rfloor$ from each transform. For the exponential at a
fixed $x>0$ the integral of the remainder is $x^h\Gamma(-h)$ by
scaling and repeated integration by parts. Its constant sign
permits integration against each distribution before subtraction.
The integral in \eqref{eq:mellin}, before division by $\Gamma(-h)$,
is strictly positive and continuous
for $0\le h<4$. At infinity use boundedness of the density near
zero to get $Y(t)=O(t^{-p-1})$. At zero use the fourth-order
cancellation. Thus $d$ vanishes at $j=0,1,2,3$. Since $1/\Gamma(-h)$
has a simple zero at each such $j$, the derivative $d'(j)$ has
sign $(-1)^{j+1}$. At $j=0$ the right derivative suffices.
For $j<h<j+1$, \eqref{eq:mellin} gives the same sign
$(-1)^{j+1}$ for $d(h)$ itself.

Put $R(h)=1+d(h)/[\rise{a}{h}c^h]$. The identity
\[
 \frac{H_{K+h}(T)}{1+1/(a+h)}
        =\frac{R(h)R(h+2)}{R(h+1)^2}
\]
now proves all four strict sign statements. At each contact the
three derivative contributions have the same sign after subtracting
twice the middle one.
\end{proof}

This proves the slope in Theorem~\ref{th:finite}. The return
to equality concerns one fixed law. Beyond a finite $K_s$ the
optimal value remains strictly below the Erlang curve by descent.

\section{How much can the sixth moment reveal?}\label{sec:jump}

For an integer $j\ge1$ and a PH law $T$, let $M_j(T)$ be the
smallest number of transient states in a representation matching
its first $j$ raw moments. The fit may have cycles or an initial atom at zero.
It need not agree with the original law beyond the prescribed
moments. Write $d_i(T)=m_i(T)/i!$ for $i\ge0$ and again omit
the argument when it is clear. By Theorem~\ref{th:main}
and \eqref{eq:count},
\[
  M_j\ge\lceil B_k\rceil\qquad
  \text{for integers } 1\le k\le\min(5,j-1).
\]

\subsection{The example with 26 stages}

Horv\'ath and Telek~\cite{HT} study how to match $2N-1$ feasible
moments with an acyclic chain of order $N$. We will use a more
restricted family to build the fit. For a common rate, fitting
a mixture of Erlang laws reduces to a discrete moment problem
on the possible lengths~\cite{CLMM}. We prove the lower bound
even for chains with arbitrary returns.

Let $w_\ell$ be the probability of starting with $\ell$ stages left.
Each stage has an independent exponential duration of rate $r$.
The different starts share the final stages. The chain therefore
needs at most the largest length, and
\begin{equation}\label{eq:mix}
 d_j=r^{-j}\sum_\ell w_\ell\binom{\ell+j-1}{j}.
\end{equation}
For the service time $X$ in the introduction, take $r=1$ and weights $2/20,1/20,17/20$
on lengths $2,19,26$. Then
\[
 20(d_0,\ldots,d_6)=(20,465,6163,57030,411092,2456263,12651387).
\]
Using $H_k=(k+1)d_{k-1}d_{k+1}/(k d_k^2)$ gives
\[
 B_4(X)=\frac{301367968037}{12208432297}\in(24,25),\qquad
 B_5(X)=\frac{26009482498729}{1039164281779}\in(25,26).
\]
Thus $M_5\ge25$ and $M_6\ge26$. The original chain gives $M_6=26$.

For a matching upper bound on $M_5$, take a second chain $Y$ with
rate $65/67$. The table gives its exact starting probabilities
with common denominator $D=1779416329726151424$.
\begin{center}
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
$\ell$ & $D w_\ell$ & $w_\ell$ (approx.) &
$\ell$ & $D w_\ell$ & $w_\ell$ (approx.)\\
\midrule
1 & 107959955038452825 & 0.0607 & 7  & 19430347449597700   & 0.0109\\
3 & 25724564696673540  & 0.0145 & 24 & 23170208239632960   & 0.0130\\
5 & 40952541008700090  & 0.0230 & 25 & 1562178713293094309 & 0.8779\\
\bottomrule
\end{tabular}
\end{center}
We obtained the weights by solving \eqref{eq:mix} for $j=0,\ldots,5$
with the target values $d_j(X)$. The binomial polynomials have
degrees zero to five and the six lengths are distinct, so the system
is nonsingular. Direct substitution verifies $M_5=25$.

How much would the sixth moment have to change to admit a fit of
size 25? For any such fit $Z$ to the first five moments,
\[
 \frac{m_6(Z)}{m_6(X)}=\frac{H_5(Z)}{H_5(X)}
     \ge \frac{30/29}{H_5(X)}
     = 1+\frac{5062575709}{150825635553516}.
\]
The necessary increase is at least $0.00335\%$. In the displayed
fit it is about $0.01637\%$. These bounds on the smallest increase
assume the other five moments are exact.

If all three moments in $H_5$ have relative errors at most $e<1$,
the ratio can increase by a factor of at most
$((1+e)/(1-e))^2$. At $e=8\cdot10^{-6}$ that factor is still
smaller than $(30/29)/H_5(X)$. Thus errors of eight parts per
million in these three inputs preserve the exclusion of 25 states.
This is a deterministic tolerance, with no sampling assumptions.

\paragraph{Can any one lower-order ratio detect the extra state?}
Suppose we can reweight the law by $\exp(-uT)$ for $u\ge0$, or
look at the time remaining at age $a\ge0$ conditional on survival.
Each operation preserves the PH dimension bound. For the residual
law, start the chain from the conditional distribution of its
state at $a$. Even with these operations, no individual test
$B_k$ with $1\le k\le4$ detects the need for a 26th state in $X$.

To see this, let $n\ge1$ be an integer. Consider any mixture $X'$
of Erlang laws at rate $r$ with lengths in $\{1,\ldots,n+1\}$. Tilting changes the rate to $r+u$
and gives unnormalized weights $c^\ell w_\ell$, where $c=r/(r+u)$.
Subtract $c^{n+1}w_\ell$. The remaining weights are nonnegative
and supported on lengths at most $n$. For the residual law, condition on $X'>a$. The probability
that no stage has ended is then $\exp(-ra)/\Prob(X'>a)$.
On this event the remaining time has the original law, by
memorylessness and the common rate. If a stage has ended, at
most $n$ remain.
These operations on Erlang mixtures are standard~\cite{WW}.

Up to time scale, either operation thus gives a mixture of the
original law and Erlangs of lengths at most $n$. The same holds
after any finite sequence of operations, since the shorter
components stay short. For the resulting law $Z$,
\eqref{eq:linear} gives $H_k(Z)\ge\min\{H_k(X'),\gamma_n(k)\}$.
Take $X'=X$ and $n=25$. We have $B_4(X)<25$. Every further tilt
of $Z$ by $\exp(-uT)$ with $u\ge0$ still passes that test.
Lemma~\ref{lem:down} gives $B_k(Z)\le25$ throughout $1\le k\le4$.
This conclusion concerns each ratio separately. Knowing an entire
survival curve would give more information.

\subsection{Five moments of a single exponential}\label{sec:fixed}

The size of the increase need not be small. Keep the first five
moments fixed at $m_j=j!$, just as for one exponential of mean one.
Its sixth moment would be $720$. What happens if we reduce only
that last number?

To find the lower limit, consider
\[
 P(t)=t^3-9t^2+18t-6.
\]
With the prescribed moments, direct expansion gives
$\E[P(T)^2]=m_6-684$. The polynomial has three positive simple
roots. Thus $m_6\ge684$. Equality would require a distribution supported
on the three roots, whereas a PH law of positive mean has a density
on $(0,\infty)$. As $m_6$ decreases to $684$, the waiting time
must concentrate near those roots.

\begin{theorem}[A fixed five-moment list]\label{th:fixed}
Let $m_j=j!$ for $1\le j\le5$ and $m_6=684+\delta$ with
$0<\delta<36$. These moments are realizable, and
\[
 M_5=1,\qquad
 \frac{91}{\delta}-5<M_6\le
       3\left\lceil\frac{324}{\delta}\right\rceil+1 .
\]
\end{theorem}

For $m_6=685$, using the fifth ratio directly gives
$B_5=52/17$, hence a lower bound of only four states. The proof
below applies the ratios to the time remaining after a suitable
age. This raises the lower bound to 87.

The table rounds the strict lower bound to the next admissible
integer. The last column
counts the states in the explicit construction below. The gap
between the columns leaves room for smaller chains.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$m_6$ & Lower bound on $M_6$ & Erlang order $q$ & States used ($3q+1$)\\
\midrule
$690$   & 11  & 48    & 145\\
$685$   & 87  & 318   & 955\\
$684.1$ & 906 & 3,234 & 9,703\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
\emph{Lower bound.}
Write $r_1<r_2<r_3$ for the roots of $P$,
$Q(t)=(t-r_1)(t-r_2)$ and $L=r_3-r_2$. Beyond the middle root,
$Q(T)^2$ is a polynomial in the remaining time $T-r_2$ with
nonnegative coefficients. This lets us combine three consecutive
inequalities. For any fit with $s$ states we will show
\begin{equation}\label{eq:gap}
  \E[P(T)^2]\ge\frac{L^2}{s+5}\E[Q(T)^2].
\end{equation}
For $T\le r_2$ the stronger pointwise inequality
$P(T)^2\ge L^2 Q(T)^2$ holds. For the other times let
$U$ have the conditional law of $T-r_2$ given $T>r_2$.
This choice of age serves two purposes. The remaining time is
again PH with at most $s$ states, and
\[
 Q(r_2+U)^2=U^2(U+r_2-r_1)^2
\]
is a sum of powers of orders two, three and four with positive
coefficients.

Put $u_j=\E U^j$. For $j=2,3,4$ apply Theorem~\ref{th:main} at
order $j+1$ to the remaining time. Completing the square gives
\begin{align*}
 \E[U^j(U-L)^2]
 &\ge\frac{s+j+1}{s+j}\frac{u_{j+1}^2}{u_j}
              -2L u_{j+1}+L^2u_j\\
 &\ge \frac{L^2u_j}{s+j+1}\ge\frac{L^2u_j}{s+5}.
\end{align*}
Combining the three inequalities and restoring the probability
of survival proves \eqref{eq:gap}.

To evaluate the right side, put $r=r_3$. The prescribed moments
give $\E[T^jP(T)]=0$ for $j=0,1,2$.
As $Q(t)^2-Q(r)Q(t)=P(t)(t+2r-9)$, we get
\[
 \E[Q(T)^2]=P'(r)(r-7+6/r)=36/r,
\]
where the last equality uses $P(r)=0$. Evaluating $P$ at rational
endpoints locates its roots in $(0,1)$, $(2.29,2.295)$ and
$(6.289,6.290)$. Thus $36L^2/r>91$, giving the lower bound.

\emph{Upper bound.}
We give an explicit instance of moment matching by mixtures of
Erlang laws of common order~\cite{JT}. Fix an integer $q\ge2$.
Let $G$ have law $\Gam(q,1)$ and let $V$ be independent of $G$
with density $(q-1)(1-v)^{q-2}$ on $(0,1)$. Since
$\E V^j=j!/(q)_j$, the product $VG$ has moments $j!$.
Replace $V$ by a three-point law $W$ with the same first five
moments, independent of $G$. Then $WG$ uses at most $3q$ states.

Here is the three-point construction and its error. The polynomial
\[
 A(v)=v^3-\frac{9v^2}{q+4}
       +\frac{18v}{(q+3)(q+4)}
       -\frac{6}{(q+2)(q+3)(q+4)}
\]
satisfies $\E[V^j A(V)]=0$ for $j=0,1,2$ by the moment formula.
It has three simple roots in $(0,1)$. Otherwise multiplying $A$
by the product of the linear factors at its interior sign changes
would give a polynomial of constant sign and zero integral.
Use those roots as nodes and the integrals of their quadratic
Lagrange basis polynomials as weights. Division by $A$ shows
that this rule integrates all polynomials of degree at most five
exactly. Applying it to the squares of the basis polynomials
shows that all weights are positive.

Since $A(W)=0$ and $v^6-v^3A(v)$ has degree at most five, the
sixth moment of $WG$ falls short of $720$ by
\[
 (q)_6\E[V^3A(V)]
      =36\frac{(q-1)q(q+1)}{(q+2)(q+3)(q+4)}.
\]
Consequently $\E[(WG)^6]=684+\delta_q$, where
\[
 \delta_q=36\frac{9q^2+27q+24}{(q+2)(q+3)(q+4)}<\frac{324}{q}.
\]
As soon as $\delta_q\le\delta$, mix $WG$ with an exponential
of mean one. A weight $(\delta-\delta_q)/(36-\delta_q)$ on the
exponential gives exactly the desired sixth moment and costs at
most one further state. The choice $q=\lceil324/\delta\rceil$
always works. The smaller values of $q$ in the table follow by
substitution in the exact formula for $\delta_q$.
\end{proof}

\subsection{Prescribing the exact number of states}

The preceding theorem gives bounds for a single fixed list of
five moments. If we allow those five numbers to vary, we can also
prescribe the exact state count after the sixth moment is added.
\begin{theorem}[One additional moment]\label{th:jump}
For each integer $n\ge2$ there is a strictly positive acyclic PH
law for which
\[
                       M_5=3,\qquad M_6=n+2.
\]
Both numbers are unchanged if all fits must be strictly positive.
The five-moment fit can be a mixture of three exponentials.
\end{theorem}

The proof in Appendix~\ref{sec:app} uses two sharply separated
time scales.
One part of the argument counts states with short expected total
occupation. The other removes the time spent in two such states,
then applies the fifth-order inequality to what remains. The
appendix also shows that both this example and the service example
occur on open sets of moment lists arbitrarily close to the given
ones.

\section{What can a sample establish?}\label{sec:sample}

The six moments in Section~\ref{sec:fixed} with $m_6=685$ force
at least 87 phases. Could a random sample from such a law even
rule out a one-phase match to those moments? The answer depends
on what the chain must reproduce.

For a
PH law $F$ of positive mean, write $D(F)$ for the least number
of transient states representing $F$ itself. Recall that $M_j(F)$
only asks for a match to the first $j$ moments. Always
$M_j(F)\le D(F)$. We first consider $M_j(F)$, then turn to $D(F)$.
For example, suppose 27 independent observations all lie within
ten percent of a common positive value. We will see why this
rules out $D(F)\le20$ at the five percent level, even when we
choose the common value after seeing the data.

\subsection{Why exact moment matching is hard to test}

A rare long wait can change several moments while leaving almost
every sample of a given size unchanged. Within the PH class we can
arrange for the altered moments to match those of a single phase.

\begin{proposition}\label{prop:dense}
Fix a positive integer $r$. For every PH law $F$ of positive mean
and $0<\eta<1$, there is a PH law $G$ of the form
$(1-\eta)F+\eta H$ with $M_r(G)=1$. Consequently, for any fixed
sample size, a test of $M_r=1$ with size at most $\alpha$ over
all PH laws has rejection probability at most $\alpha$ at
\emph{every} PH law.
\end{proposition}

\begin{proof}
First, every sufficiently small perturbation of the vector
$(1!,2!,\ldots,r!)$ can be realized by a PH law. To see this,
take successive independent exponential stages of rate two,
stopping after each with probability $1/2$, independently of the
holding times. The total time is exponential of mean one, as
summing the geometric series of Laplace transforms shows.

Keep the first $r+1$ possible lengths as separate components with
probabilities $2^{-\ell}$, $1\le\ell\le r+1$. The remaining
component has probability $2^{-(r+1)}$ and consists of $r+1$
stages followed by an independent exponential of mean one. Thus
all components are finite PH laws. Keep this last weight fixed.
The matrix taking the other weights to moments of orders zero
through $r$ has entries $2^{-j}(\ell)_j$ in row $j$, column $\ell$.
These polynomials have successive degrees zero through $r$ and the
lengths are distinct. The matrix is invertible. Small perturbations
with the zeroth moment fixed therefore keep all weights positive.

For $L$ sufficiently large, choose a PH time $Z$ with
\[
  \E[Z^j]=j!-\frac{1-\eta}{\eta L^j}m_j(F),
       \qquad 1\le j\le r .
\]
Let $H$ be the law of $LZ$. Then $m_j(G)=\eta L^j j!$ for
$1\le j\le r$. A chain that starts in absorption with probability
$1-\eta$ and otherwise waits an exponential time of mean $L$
matches these moments.

In a sample of size $n$ from $G$, the probability that all draws
come from $F$ is $(1-\eta)^n$. Thus the rejection probability
under $F$, multiplied by $(1-\eta)^n$, is at most $\alpha$.
Let $\eta$ decrease to zero.
\end{proof}

The testing implication is an instance of Romano's total variation
criterion~\cite[Theorem~1(i)]{Rom}, following the impossibility
result of Bahadur and Savage~\cite{Bah} for the mean. Here the
construction verifies the required density within the PH class,
since $\sup_A|F(A)-G(A)|\le\eta$. The class has no common upper
bound on time scales. If the fit must have no atom at zero,
replace $m_j(F)$ in the formula for $Z$ by $m_j(F)-j!$.
A mixture of two exponentials of means one and $L$ now fits the
moments. The same argument applies to the hypothesis that at most
two phases suffice with this restriction.

\paragraph{What a bound on the mean changes.}
Suppose we know in advance that $\E T\le B$ for some $B>0$.
Then a one-state match to just three moments implies
\begin{equation}\label{eq:known-mean}
  \Prob(0.9B\le T\le1.1B)<0.7 .
\end{equation}
To see this, measure time in units of $B$. Write $\mu=\E T\le1$.
A one-state fit gives $m_j=\mu j!b^{j-1}$ for $j=1,2,3$, where
$b\ge\mu$ is the mean hold conditional on starting in the state.
If $b\le0.6$, Markov's inequality gives an upper bound of $2/3$.

Otherwise put $q(y)=y(1-y/4)^2$. The moments give
$\E[q(T/b)]=3\mu/(8b)$. On $[0.9,11/6]$ the minimum of $q$
occurs at an endpoint and exceeds $15/28$. For $0.6<b\le1$,
a time in $[0.9,1.1]$ therefore gives $q(T/b)>15/28$.
For $b\ge1$ it gives $bq(T/b)\ge q(T)>15/28$.
In either case the nonnegative quantity on the left has mean
at most $3/8$, which proves \eqref{eq:known-mean}.

Thus if all nine independent waits in a fixed sample lie in
the prescribed interval, we can reject a one-state fit to the
first three moments at level $0.7^9<0.041$. We must know $B$
before observing the sample.
For example, an Erlang law of mean $B$ with 10,000 states has
variance $B^2/10{,}000$. By Chebyshev's inequality the test
rejects with probability at least $0.99^9>0.91$ under this law.

\subsection{A test for the order of the distribution}

Let $T_1,\ldots,T_n$ be independent, uncensored observations
from $F$ with empirical distribution function $F_n$. To test
$D(F)\le s$, choose an age $a\ge0$, a tilt $u>0$, an order
$1\le k\le5$ and $\ell\in\R$. Put
\begin{equation}\label{eq:kernel}
 \begin{split}
  g(x)&=e^{-ux}x^{k-1}P(x),\qquad
  P(x)=x^2-2\ell x+\ell^2/\g(k),\quad x>0,\\
  h(t)&=\begin{cases}
           0 & t\le a,\\
           g(t-a) & t>a .
       \end{cases}
 \end{split}
\end{equation}
Under the hypothesis, $\E[h(T)]\ge0$. Indeed the time remaining
given survival to $a$ still admits $s$ phases, as does its
exponential tilt. Apply Theorem~\ref{th:main} to that law in the
linear form \eqref{eq:linear}, then multiply by the positive
normalizing constants. Here the tilt has a second purpose. It
keeps the contribution of an arbitrarily long observation bounded.

\begin{samepage}
\begin{proposition}\label{prop:sample}
Let $0<\alpha<1$ and put
\[
 e_n=\sqrt{\frac{\log(2/\alpha)}{2n}},\qquad
 V(h)=|g(0+)|+\int_0^\infty |g'(x)|\dd x .
\]
With probability at least $1-\alpha$, every choice in
\eqref{eq:kernel} for which
\begin{equation}\label{eq:test}
   \frac1n\sum_{i=1}^n h(T_i)+e_n V(h)<0
\end{equation}
gives a valid lower bound $D(F)\ge s+1$. This holds simultaneously
over the choices of $s,a,u,k,\ell$ at the given sample size.
\end{proposition}
\end{samepage}

\begin{proof}
The Dvoretzky-Kiefer-Wolfowitz inequality with Massart's
constant~\cite{DKW,Massart} gives
$\sup_t|F_n(t)-F(t)|\le e_n$ with probability at least $1-\alpha$.
On this event the error in the sample mean of $h$ is at most
$e_nV(h)$. To include ties and the jump at $a$, write
\[
 h(t)=g(0+)\ind_{\{t>a\}}
       +\int_0^\infty\ind_{\{t>a+x\}}g'(x)\dd x .
\]
The two survival probabilities, empirical and true, differ by at
most $e_n$ at every argument. The derivative is integrable near
zero also for $1<k<2$, and the exponential controls the tail.
This is the one-dimensional bounded variation estimate
(cf.~\cite[Theorem~1]{AD}). Thus \eqref{eq:test} is impossible
on this event for any $s\ge D(F)$.
\end{proof}

One can evaluate $V(h)$ from the successive values of $g$ at
$0+$, its positive critical points and infinity, adding the jump
from zero at the start. The critical points are the positive zeros
of the cubic $(k-1-ux)P(x)+xP'(x)$. The search can be countable.
Every strict rejection persists on approximating the parameters
by rational numbers, taking $a$ from above to preserve ties and
keeping $k=1$ fixed when it occurs. For $k>1$ the integral defining
$V$ is locally continuous by dominated convergence. This test
requires no fit of a generator. It need not detect every law
outside $\Ph_s$.

\subsection{A range test for 27 observations}\label{sec:range}

For the 27 observations at the start of this section it pays to
calibrate the range directly. The following is a separate test, with the
sample size and relative width fixed in advance.

\begin{corollary}\label{cor:range}
If $D(F)\le20$ and $n=27$, then
\[
 \Prob\bigl(0<\min_i T_i,\ \max_i T_i\le(11/9)\min_i T_i\bigr)
 \le (5/6)^{26}(27-26\cdot5/6)<0.047.
\]
\end{corollary}

\begin{proof}
For any $b>0$, apply \eqref{eq:kernel} to $T/b$ with $a=0$,
$k=5$, $u=4.7$ and $\ell=1.01$. Since $\gamma_{20}(5)=25/24$,
the function
\[
 f(x)=e^{4.7(1-x)}x^4\bigl(x^2-2.02x+1.01^2\cdot24/25\bigr)
\]
has nonnegative expectation at $T/b$. We use just two bounds,
\[
 f(x)\le 0.149\quad(x\ge0),\qquad
 f(x)\le-0.0298\quad(0.9\le x\le1.1).
\]
For verification, the cubic above has roots in
$(0.4528,0.4529)$, $(0.996,0.997)$ and $(1.847,1.848)$ by
sign changes. The outer two are maxima. On either outer interval
$[v,w]$ an upper bound is
$e^{4.7(1-v)}w^4\max\{P(v),P(w)\}$. On $[0.9,1.1]$ the maximum
occurs at an endpoint. The script \texttt{checks/sampling.py}
checks these comparisons by rational bounds on the exponential.

It follows that the mass of $[0.9b,1.1b]$ is at most
$0.149/(0.149+0.0298)=5/6$. To allow a choice of $b$ after
seeing the sample, use the order statistic argument for tolerance
limits~\cite{Wilks}. Write $T_i=F^{-1}(U_i)$ using the generalized
inverse and independent uniform variables on $(0,1)$.
All observations in an interval of mass at most $p$ must come
from uniforms in an interval of length at most $p$. This remains
true at atoms, since $F(T_i-)\le U_i\le F(T_i)$.
Integrating over the smallest uniform gives
\[
 \Prob\bigl(\max_i U_i-\min_i U_i\le p\bigr)
   =n\int_0^1\min\{p,1-v\}^{n-1}\dd v
   =p^{n-1}\bigl(n-(n-1)p\bigr).
\]
A positive sample fits in some $[0.9b,1.1b]$ exactly when its
maximum is at most $11/9$ times its minimum. Take $p=5/6$.
\end{proof}

For comparison, the density bound of He et al.%
~\cite[Lemma~1]{HHHT} implies $f(ct)\ge c^{s-1}f(t)$ for a PH
density on positive times and $0<c<1$. Integrating gives
$F(b)-F(cb)\le1-c^s$. At $s=20$ and $c=9/11$ this gives about
$0.982$, compared with $5/6$ above. We have not optimized either
the interval bound or the sample size.

The range test assumes a fixed sample of independent waits from
the same PH law. Selecting a narrow group within a larger sample
or stopping when the test succeeds would require another calibration.

\section{What the bounds tell us}

The fifth ratio is the last one that gives a valid state count
through \eqref{eq:count} without further assumptions. The restriction
comes from returns. On a path without returns the time is a sum
of at most $s$ independent exponential holds. Padding with zero
means and using \eqref{eq:dir} gives a scale mixture of an Erlang
law of shape $s$. Thus acyclic chains satisfy the bound at every
real order. The counterexamples in Section~\ref{sec:cycle} concern
the larger PH class. Using one as a counterexample for a numerical
integration method would require meeting the other conditions on
that method as well.

What happens with four or five states? Gottlieb et al.%
~\cite[Remark~5]{GGL} report the bound at every integer order
for chains whose strongly connected components have at most
three states. The density argument in~\cite{RK} covers real
orders in dimensions two and three. We have a finite threshold
for every $s\ge6$. A second question is how few states suffice
to violate the bound at order six. The example in
Section~\ref{sec:cycle} uses 1,818. It leaves open whether
a smaller network can do the same.

For observed waiting times the target matters. The range test
in Section~\ref{sec:range} can rule out a small model for the
entire distribution. Proposition~\ref{prop:dense} shows why
a one-state match to finitely many moments cannot in general be
ruled out this way. Even a bound on the mean can change the
answer, as in \eqref{eq:known-mean}. It matters whether that
bound comes from information available before sampling.

\section*{Code and verification}\label{proof-checks}

The \href{https://github.com/Krymonota/phase-type-moments}{companion
repository \texttt{Krymonota/phase-type-moments}} contains the
source, executable checks and the Lean proof.
\IfFileExists{./revision.tex}{The exact sources are at \href{https://github.com/Krymonota/phase-type-moments/tree/b2d5d14d913f924b829d57882b9a725038902e1b}{commit \texttt{b2d5d14d913f}}.
\space}{}
The Python checks use integer and rational arithmetic. They expand
the two polynomial certificates, check the sign of each finite
counterexample, reproduce the moment calculations and bound
the error probabilities in \eqref{eq:known-mean} and
Corollary~\ref{cor:range}.

The Lean proof starts with the recursive representation in
Section~\ref{sec:integer}. It treats each average as a positive
linear functional on its domain. In the namespace
\texttt{PhaseTypeMoments}, \texttt{scalar\_integer\_steps}
proves Proposition~\ref{prop:integer} from the derivative data
and recurrence. The theorem \texttt{RenewalModel.ratio} then
derives the five integer bounds by induction, including the
log-convexity inputs to the scalar step. The corollary
\texttt{ratio\_with\_atom} handles initial absorption.
The derivation of the representation from the chain, the equality
cases, real orders, limits and statistical results use the written
proofs.

The paper, figures and \TeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The code is licensed under the
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License 2.0}.

\paragraph{Contributions and use of AI.}\leavevmode\phantomsection\label{ai-use}%
I came to this question about waiting times through a project in
marine science. I chose to pursue it and asked for a comparison
with earlier bounds, an explanation of where the fifth order
enters and proofs that others could check in Lean.

OpenAI Codex, including GPT-6.3 Astra, located the conjecture of
Weng, Yu and Zhu~\cite{WYZ}, developed the proofs and examples,
wrote the code and drafted the paper. Separate Codex runs reviewed
the arguments, references and calculations.

My review of the paper and its revisions focused on the main
claims and the outline of the argument. I did not check the
derivations or code in detail.

\appendix
\section{Prescribing the state count after six moments}\label{sec:app}

We first give a certificate depending only on six moments. It
counts states according to expected total time in them, including
returns. Even a state whose individual visits are brief may have
large total occupation.

\begin{lemma}[Separating short and long occupations]\label{lem:trace}
Let $n\ge2$ be an integer and $g>0$. Suppose $d_1-d_4/g^3$, $d_3-d_4/g$ and $d_5-10g d_4$
are positive and
\begin{equation}\label{eq:split}
  (d_1-d_4/g^3)(d_3-d_4/g)>d_2^2,\qquad
  \frac{6d_4d_6}{5(d_5-10g d_4)^2}<\frac{n+4}{n+3}.
\end{equation}
Then $M_6\ge n+2$.
\end{lemma}

\begin{proof}
Fix a fit with $s$ transient states, initial row $\beta$ of mass at most one, transient
generator $Q$ and $N=(-Q)^{-1}$. Then $d_j=\beta N^j\ind$ for
$j\ge1$. Write $h_i=N_{ii}$, the expected total occupation of
$i$ starting from $i$. Call a state long if $h_i\ge g$.

Consider paths hitting a long state. For $1\le j\le3$ their
contribution to $d_j$ is at most $d_4/g^{4-j}$. Indeed condition
on first hitting such a state $i$ at time $t$. The conditional
$j$th moment divided by $j!$ is
\[
  \sum_{\ell=0}^j \frac{t^\ell}{\ell!}(N^{j-\ell}\ind)_i.
\]
Each term increases by at least a factor $g$ on increasing $j$
by one, since $(N^{a+1}\ind)_i\ge h_i(N^a\ind)_i$. Paths avoiding
all long states therefore have contributions $d'_1,d'_2,d'_3$
with $d'_1d'_3>(d'_2)^2$. If there were at most one short state,
such paths could only give a subprobability mixture of a single
exponential and immediate absorption. This would give equality.

We have found at least two short states. Delete the time in any
two of them, leaving duration $S$.
The trace on the other states is still a homogeneous chain.
Indeed skip every excursion through the deleted states, including
an initial excursion, and thin returns to the same state by summing
a geometric number of exponential holds. This can produce a zero
atom. This is the zero-one reward construction~\cite[p.~18]{HRBF}.
Let $D$ be diagonal with $D_{ii}=1$ on retained states and
$D_{ii}=0$ otherwise. Kac's
moment formula~\cite[eq.~(4)]{FP} gives
$d_j(S)=\beta(ND)^j\ind$ for $j\ge1$. To see this, integrate
over $j$ ordered observation times in retained states and use the
Markov property between successive times.

Deleting an index $i$ at one specified position in a product
contributing to $d_j$ costs at most $h_i d_{j-1}$ for $j\ge2$.
In fact, for any states $a,b$,
\[
   N_{ai}N_{ib}\le h_iN_{ab},\qquad N_{ai}\le h_i.
\]
The first is the path product inequality~\cite{JS}.
Indeed, the hitting probability of $i$ from $a$ is $N_{ai}/h_i$.
Only
occupation of $b$ after that hit is counted on the left of the
first inequality. The second handles the last position. Summing
over the two deleted states and five positions gives
$d_5(S)\ge d_5-10g d_4>0$. Also $d_4(S)\le d_4$ and $d_6(S)\le d_6$.
Thus $H_5(S)<(n+4)/(n+3)$. Theorem~\ref{th:main} forces at least
$n$ retained states.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:jump}]
For $0<\eps<1$ put $\eta=\eps^{7/2}$. With probability $\eta/(1+\eta)$ take
an Erlang law of order $n$ and mean one. Otherwise choose between
exponential laws of means $\eps$ and $\eps/2$ with equal probability.
This uses $n+2$ states. For every integer $j\ge0$ the normalized moments satisfy
\begin{equation}\label{eq:jumpmom}
 (1+\eta)d_j=\eps^j u_j+\eta c_j,\qquad
 u_j=(1+2^{-j})/2,\qquad c_j=\binom{n+j-1}{j}/n^j.
\end{equation}
For $j\le3$ the short part dominates as $\eps\downarrow0$, while
for $j\ge4$ the long part dominates. For fixed $0<g<c_5/(10c_4)$ the ratio
of the two sides of the first inequality in \eqref{eq:split}
tends to $u_1u_3/u_2^2=27/25$. The left side of the second tends to
$6c_4c_6/[5(c_5-10g c_4)^2]$. At $g=0$ this is
$(n+5)/(n+4)<(n+4)/(n+3)$. Choose $g$ small and positive first,
then $\eps$ small. The lemma gives the full lower bound.

To match the first five moments, consider the two Hankel matrices
$C_\ell=(d_{i+j+\ell})_{0\le i,j\le2}$, $\ell=0,1$.
Both are positive definite for sufficiently small $\eps$.
Divide their rows and columns in order by
$\eps^{\ell/2},\eps^{1+\ell/2},\eps^{7/4}$.
The limit has leading block $(u_{i+j+\ell})_{0\le i,j\le1}$,
a positive definite Gram matrix on the two short scales, a
positive last entry $c_{4+\ell}$ and zero intervening entries.
The rank of $C_1$ forces at least three states even with an atom,
by factoring $d_{i+j+1}=(\beta N^i)(N^{j+1}\ind)$.
For general Hankel rank bounds see He and Zhang~\cite[Lemmas~3.1
and~3.2]{HZ}.

The exponential mixture fit is a classical moment construction
\cite[p.~136]{Whitt}. For completeness, on polynomials of degree
at most two define the inner product with Gram matrix $C_0$ in
the power basis. Define $V$ by
$\langle x^i,Vx^j\rangle=d_{i+j+1}$. It is positive definite
and self-adjoint. Since $V^i1=x^i$ for $i\le2$, the vector $1$ is
cyclic. Its spectral measure gives three distinct positive nodes
with positive weights summing to one. Its moments through degree
four are the entries of $C_0$, and the fifth is
$\langle x^2,Vx^2\rangle=d_5$. Using the nodes as exponential
means therefore reproduces $m_1,\ldots,m_5$.
\end{proof}

\paragraph{Exact example and scale of the effect.}
For $n=25$, $\eps=10^{-12}$, $\eta=10^{-42}$ and $g=1/84100$,
both matrices are positive definite. The first ratio in
\eqref{eq:split} exceeds $1.07$, and the second left side is
below $1.03556<29/28$. Thus the minimum rises from three to
twenty-seven. Here $24.99<B_5<25$. These comparisons use only
rational numbers in \eqref{eq:jumpmom}. The long branch is so rare
that this example concerns exact inputs, with no assurance of
recovery from a finite sample.

\subsection*{Nearby moment lists}

Do these examples depend on exact coincidences? Every neighborhood
in $\R^6$ of either six-moment vector, the one in the service
example or any of those in Theorem~\ref{th:jump} constructed above,
contains a nonempty open set on which \emph{both} minimum state
counts stay the same.

For the service example, $B_4>24$ and $B_5>25$ persist under
small changes of the moments. The six weights for the fit with
25 stages depend continuously on the first five moments and
stay positive. For Theorem~\ref{th:jump}, the strict tests in
Lemma~\ref{lem:trace} and positive definiteness of $C_0,C_1$ also
persist. It remains to realize a whole open set of six-moment lists
with the original number $s$ of states.

Write the original acyclic representation as $(\alpha_0,Q_0)$,
with $Q_0$ upper triangular. Interpolate linearly to a positive
starting row $\alpha_1$ of mass one and
$Q_1=-\diag(1/b_i)$ with distinct $b_i>0$. At each interpolation
parameter $0<t\le1$ all starting probabilities and exit rates are
positive. Hence we can vary the diagonal of the generator and the
first $s-1$ starting probabilities in a neighborhood, leaving the
off-diagonal entries fixed.

The Jacobian of $d_j=\alpha(-Q)^{-j}\ind$, $1\le j\le6$, in these
coordinates has rank six at $t=1$. Indeed, a linear dependence
between its rows with coefficients $a_j$ would give
$R(x)=\sum_{j=1}^6a_j x^j$. The starting probabilities give
$R(b_i)=c$ for all $i$, and the diagonal variations give
$\alpha_{1,i}b_i^2R'(b_i)=0$. Thus $R-c$ has $s\ge4$ distinct
double roots and degree at most six. It vanishes identically.
Since $R(0)=0$, all $a_j$ are zero.

A nonzero minor at $t=1$ is a rational function of $t$ and can
have only finitely many zeros. It is therefore nonzero at points
arbitrarily close to $t=0$. Varying the corresponding six
coordinates and applying the inverse function theorem proves
the claim. This argument gives no uniform tolerance as $s$ grows.

\end{document}